\documentclass[12pt,a4paper]{article}
\usepackage[hmargin=27mm,top=23mm,bottom=25mm]{geometry}
\usepackage{amsmath,amsthm,mathtools,microtype,needspace}
\usepackage[hidelinks,unicode]{hyperref}
\usepackage[T1]{fontenc}
\usepackage{newtxtext,newtxmath}

\hypersetup{pdftitle={Simultaneous local comparison on the arithmetic tensor curve},pdfauthor={Zirun Nie},pdflang={en}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\AtBeginDocument{\fontsize{12bp}{19bp}\selectfont}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\qb}{\overline{\mathbb Q}}

\newcommand{\WF}{W_{F_v}}
\newcommand{\HH}{H^\circ}
\newcommand{\dd}{D_{\mathrm{a}}}
\newcommand{\js}{\jmath}

\newcommand{\la}{\mathcal L}
\newcommand{\cat}{\mathcal P}

\newcommand{\mwt}{\mathrm{wt}}

\newcommand{\der}{\mathrm{der}}
\newcommand{\GSpin}{\mathrm{GSpin}}
\newcommand{\Sp}{\mathrm{Sp}}

\newcommand{\SU}{\mathrm{SU}}

\newcommand{\SL}{\mathrm{SL}}

\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Ad}{Ad}
\DeclareMathOperator{\Lie}{Lie}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Gal}{Gal}

\begin{document}
\begin{center}
{\fontsize{18bp}{22bp}\selectfont\bfseries Simultaneous local comparison\\on the arithmetic tensor curve\par}
\vspace{3pt}{\large Zirun Nie\par}
{\small Qiuzhen College, Tsinghua University\par}
\vspace{3pt}Version 1.0, 2 January 2027
\end{center}

\noindent\textbf{Abstract.}
We prove the simultaneous conjugacy required in Corollary 10.8 of OpenAI's \emph{The canonical Langlands group and its local maps} for marked towers with pure comparison, available at every admissible initial price. At each finite place a single element of the Weil kernel identifies the two entire local maps on all simple factors detected by algebraic coefficients. The proof uses geometric lifts and an imaginary quadratic field split at the given prime. On the prepared towers of Paper XXII we also obtain simultaneous comparison on all classical and \(G_2\) factors, with no condition at infinity, and on every factor whose full exterior occurs. Extending the split \(E_8\) trace argument of Paper XXVI.A to the enhanced groups, we verify the cyclic trace hypothesis of Paper X and give a local obstruction in terms of field intersections. We also prove rigidity of the pure group over its component group. The algebraic factors alone include infinitely many copies of each simple type.

\section{Local maps on the algebraic factors}\label{intro}
A local map on the arithmetic tensor curve records how a prime acts in all global parameters at once. OpenAI proved that changing the curve preserves the map up to conjugacy on the subgroup generated by any \emph{one} Weil element together with the Deligne group \cite[Theorem 1.3]{X}. The conjugating element can depend on the chosen Weil element. We prove that one conjugating element works for all of them simultaneously on the quotient needed for the comparison of logarithmic connections.

To see the difficulty, act on four real planes by rotations through \(2\pi/3\) times
\[
                    a,\quad b,\quad a+b,\quad a-b
                 \qquad ((a,b)\in\mathbb F_3^2).
\]
Reverse the orientation in the first plane. Each element fixes some plane pointwise, so for that element one can correct the determinant of the reflection by reflecting in a fixed plane. No single correction works for the group. The four real constituents are inequivalent and of complex type, so their orthogonal centralizer has positive determinant. Paper X lifts this example to \(\mathrm{Spin}(8)\) and a local Weil group \cite[Example 6.9]{X}. Subbarao \cite{Sub} separates the two orientations by a fourth moment of the joint matrix entries. This is an example for abstract local maps. An additional comparison on the actual curves will be essential below.

\subsection{The marked groups}
We use the December 30, 2026 edition of \emph{The arithmetic tensor curve}. Our results use the theorems of that series as inputs, in particular the pure tensor and local comparisons of Paper XIII \cite[Theorems 75.4 and 80.1]{XIII}. We specify the inputs in Section~\ref{data}. A tower with these comparisons can be chosen at each prescribed admissible price. The two prices may be different.

Write \(\Gamma=\Gal(\qb/\Q)\), and use the global identification of \cite[Theorem 1.1]{X} to write both groups as
\[
 Z_{\Q}=\R\times K \longrightarrow W_{\Q}
                       \longrightarrow\Gamma .
\]
The first map is the Weil projection. It preserves the central time splitting. Its kernel is
\[
 D=\overline{[K^\circ,K^\circ]}=\prod_{i\in I}U_i ,
\]
where the \(U_i\) are simply connected compact simple Lie groups
\cite[Corollary 3.2]{X}. For a number field \(F\subset\qb\), let \(Z_F=\R\times K_F\) and \(W_F\) be the inverse images of \(\Gamma_F=\Gal(\qb/F)\). We have \(K_F^\circ=K^\circ\) and \(K_F/K^\circ=\Gamma_F\). Each factor has finite orbit under \(\Gamma\), acting through permutations and diagram automorphisms up to inner automorphisms.

A finite-dimensional continuous complex representation of \(Z_F\) is an \emph{algebraic coefficient} if its restriction at every infinite embedding to \(\C^\times\) is a sum of characters \(z^a\bar z^b\) with \(a,b\in\Z\). Denote their category by \(\cat_F\). For a simple object \(m=a+b\) is constant and time \(x\) acts by \(e^{mx/2}\). We use this arithmetic weight convention. The common labels give the same categories on the two towers.

Let \(I_{\mathrm a}\) consist of the indices on which some member of \(\cat_{\Q}\) is nontrivial. Equivalently we may take all \(F\), since finite induction preserves algebraicity. Put
\[
 \dd=\prod_{i\in I_{\mathrm a}} U_i,\qquad
 D_*=\prod_{i\notin I_{\mathrm a}} U_i,\qquad
 Z_F^{\mathrm a}=Z_F/D_* .
\]
Thus \(Z_F^{\mathrm a}\) retains the \emph{entire} Weil quotient. In particular it has coefficients with no algebraicity assumption on their scalar twists.

\begin{theorem}\label{local}
Take two towers with the pure comparison of Section~\ref{data}. At a finite place \(v\) of \(F\), use a common Weil localization for the two placed maps
\[
           \js_{r,v}\colon \la_v=\WF\times\SU(2)\longrightarrow Z_F
           \qquad(r=1,2).
\]
There is a \(d_v\in\dd\) such that
\begin{equation}\label{conclusion}
       \js_{2,v}(y)=d_v\js_{1,v}(y)d_v^{-1}
                      \quad\text{in }Z_F^{\mathrm a}
                      \qquad(y\in\la_v).
\end{equation}
At a rational prime \(p\) one choice works after restriction and the corresponding transport on every sheet of every number field.
\end{theorem}

The statement uses no cyclicity condition on inertia, no restriction on the Dynkin diagram and no extension of the given local field. At infinity Paper X already proves conjugacy on the full group. At a finite place the question for all of \(Z_F\) remains open in general.

\begin{corollary}\label{connections}
For these towers the two comparisons of logarithmic connections in \cite[Theorems 10.3 and 10.4]{X} can be made identical. The tensor comparison intertwines the filtered Weil--Deligne functors by tensor isomorphisms at all finite places on all field covers.
\end{corollary}
\begin{proof}
Apply \cite[Corollary 10.8]{X} since all algebraic coefficients kill \(D_*\).
\end{proof}

The pure comparison of Paper XIII already relates all the unfiltered local functors. A tensor identification of pure groups need not a priori be the restriction of the canonical identification over Weil. Even an inner automorphism of a quotient can require a conjugator outside the prescribed kernel, as the example in \cite[Example 3.10]{X} illustrates. We will deal with both issues.

\subsection{The quotient from the multiplicity formula}

On the prepared towers of \cite[Theorem 31.2]{XXII} a second argument removes the integrality condition on large parts of the group. For each \(\Gamma\)-orbit choose a representative \(i\) and let \(F_i\) be its stabilizer field. Use the full projection over \(F_i\) of \cite[Proposition 8.2]{X}. It has dual group
\[
           R_i=(U_{i,\C}\times T_i)/\{(z,z^{-1}):z\in Z(U_{i,\C})\}
\]
with \(T_i\) a pinned maximal torus. Its \emph{exterior} is the list of good Frobenius classes up to finite omission. Occurrence of this exterior means that an automorphic subquotient on the corresponding quasi-split group has those classes. For any finite \(E/F_i\) let \(m_i(E)\) count the pinned locally generic discrete spectrum at the restricted exterior, with multiplicity. Section~\ref{spectral} specifies the count and proves that it is exactly the ordinary weight in Paper XXII.

\begin{theorem}\label{prepared}
For two prepared towers the conclusion of Theorem~\ref{local} holds on the product of all orbits satisfying at least one of the following conditions, retaining the full Weil quotient.
\begin{enumerate}
\item The orbit is detected by algebraic coefficients.
\item Its type is \(A,B,C,D\) or \(G_2\), with any diagram action.
\item The full exterior over \(F_i\) occurs.
\item For some finite Galois extension \(L/F_i\) we have \(m_i(L)=1\).
\end{enumerate}
One conjugator works on their union at each finite place.
\end{theorem}

Thus a possible failure is confined to orbits of types \(F_4,E_6,E_7,E_8\) with nonalgebraic adjoint action at infinity and vanishing full multiplicity over the stabilizer field. We also constrain their multiplicities over extensions. Paper X formulates a trace hypothesis in its equation (9.2). On the prepared towers we prove a character formula for the entire Galois group, Theorem~\ref{deck}. The corresponding local test, Theorem~\ref{fieldtest}, uses only the part of a completion contained in one finite extension specified by the first curve.

The two arguments have different inputs. For instance, the local comparison on algebraic exceptional factors uses no nonvanishing result about their automorphic multiplicities. In the other direction the multiplicity argument applies to classical groups with arbitrary parameters at infinity. The only use of the extra spectral data will be in Section~\ref{spectral}.

\subsection{Two further results}
Let \(H_F\) be the complex Tannaka group of \(\cat_F\) for the ordinary fiber functor. Put \(H=H_{\Q}\). All \(H_F\) have the same identity component \(\HH\), and \(H_F/\HH=\Gamma_F\).
\begin{theorem}\label{global}
Let \(b\) be an algebraic automorphism of \(H_F\) over \(\Gamma_F\). Suppose that for every finite \(L/F\) its pullback on \(H_L\) preserves the isomorphism class of each simple representation. Then \(b\) is conjugation by an element of \(\HH(\C)\). If it induces the identity modulo the derived group of \(\HH\), the conjugating element can be taken in that derived group.
\end{theorem}
For connected groups we use the reconstruction theorem of Kazhdan, Larsen and Varshavsky \cite{KLV} in its pro-reductive form \cite[Proposition 4.2.1]{Dr}. For a product of almost simple groups with a component action, Drinfeld \cite[Proposition 2.4.4 and Theorem 4.3.7(i)]{Dr} uses invariant central characters and cyclic restriction. Here the neutral group also has a protorus. Its character lattice and the way it meets the semisimple center both enter the argument.

\begin{theorem}\label{size}
The compact product \(\dd\) has countably infinitely many factors of each simple Lie type. The complementary product \(D_*\) contains infinitely many factors of type \(A_1\). In particular \(\dd\) is isomorphic to \(D\) as an abstract compact group, although the projection onto \(\dd\) has infinite kernel.
\end{theorem}
The isomorphism in the last statement forgets the Weil action. Paper X already treats all factors of type \(A_1\) by its group-theoretic criterion. The point of the last example is to determine the scope of the algebraic argument.

\section{The pure comparison and its ambiguity}\label{data}

\subsection{Inputs from the arithmetic tensor curve}
Choose the same algebraic closure, the same embeddings for the field covers and the same local Weil pointings. The following are the precise comparison data used in the proof. We use the same transport on the Artin subcategory on both towers. For a fixed prolongation and Weil localization, a change of placed maps is conjugation by \(D\) by \cite[Lemma 5.4]{X}. Its image in the pure group lies in \(\HH\).

\begin{enumerate}
\item The identification of Paper X is over Weil, preserves time, and preserves the cuspidal labels on every cover. The local label of a linear parameter is given by Paper VIII \cite[Theorems 1.1 and 1.2]{VIII}. Thus pullback preserves the algebraicity condition at infinity. By \cite[Proposition 2.1 and Corollary 2.2]{IX} the action
\[
                        q\colon Z_{\Q}\longrightarrow H(\C)
\]
is Zariski dense on each algebraic quotient, and the groups over the field covers are the corresponding open subgroups of \(H\). The map \(H\to\Gamma\) is restriction to the Artin objects.

\item Fix a prime \(\ell\) and a field isomorphism
\(\iota\colon k=\overline{\Q}_{\ell}\xrightarrow{\sim}\C\).
We use \cite[Theorem 75.4]{XIII}, identifying \(\cat_F\) with the category of semisimple geometric \(k\)-representations of \(\Gamma_F\), with scalars transported by \(\iota\). Here geometric means unramified outside finitely many places and de Rham above \(\ell\). The equivalence is symmetric tensor, preserves the fiber, the pure labels and the marked Artin actions, and is compatible with finite covers and change of sheet. In particular a finite list on the curve has as its algebraic image the transported Zariski closure of the corresponding joint Galois image. Indeed the defining tensors on the two lists agree. Equivalently, this is the Tannaka group of the subcategory generated by the list.

\item At each finite place the same equivalence identifies the unfiltered Weil--Deligne functors by a tensor isomorphism which is ordinary on Artin objects \cite[Theorem 80.1]{XIII}. The isomorphism includes the full Weil action and the full Deligne \(\SL_2\). We use it on the compact form of the latter. We may take \(\ell\ne p\) when working at \(p\).
\end{enumerate}

We call these the pure comparison data. The existence assertion here concerns a choice of tower at each prescribed price, as in \cite[Theorems 1.2, 75.4 and 80.1]{XIII}. The same data are retained in \cite[Theorem 31.2]{XXII}. The comparison of prices in \cite[Section 51.5]{XXIX} describes the transport of the marked local maps. We make no assumption about equality of numerical periods across prices.

\subsection{Connected groups and finite levels}
The closure of \(q(\R\times K^\circ)\) in \(H\) is \(\HH\). Indeed, on each finite list the pure time acts through a central algebraic torus and the image of \(K\) is a compact Lie group. The image of \(K^\circ\) is its identity component, since the quotient is profinite. Its complexification together with the time torus therefore has finite index and is connected. Conversely, the Artin representations separate all components of \(K\). Taking the inverse limit gives \(H/\HH=\Gamma\).

Write \(S=(\HH)^{\der}\) for the closed derived group. Every continuous finite-dimensional representation of \(D\) uses only finitely many factors. Indeed a small neighborhood in a matrix group contains no nontrivial subgroup, and the inverse image of this neighborhood contains all factors outside a finite set, including their product. It follows from the preceding description that the natural map
\begin{equation}\label{isogeny}
          \prod_{i\in I_{\mathrm a}} U_{i,\C}\longrightarrow S
\end{equation}
has full image on each finite stage. Here \(U_{i,\C}\) is the simply connected complexification. At a finite stage the kernel on the product of the active factors is central. Different nonzero images of simple Lie algebras commute and are distinct simple ideals. There could still be a relation among their centers. Section~\ref{lifting} excludes every such relation.

We will use a finite-level observation several times. A representation of \(\HH\) factors through the identity component of an algebraic quotient of \(H_F\). For example, lift finitely many matrix coefficients to the coordinate ring of \(H_F\) and take a finite-type quotient containing the lifts in its coordinate ring. Its kernel on \(\HH\) acts trivially, and the image of \(\HH\) is the neutral component. Indeed the remaining components are a finite quotient of \(\Gamma_F\). In particular, after replacing \(F\) by a finite extension, the representation extends to the corresponding open subgroup. An equality of morphisms on \(\HH\) with finite-dimensional target also holds on some open subgroup when the morphisms are homomorphisms. Apply the same argument to their joint image.

\begin{lemma}[The local automorphism]\label{aut}
Identify the global groups by Paper X, and hence write \(q\) for the common action on pure coefficients. At a rational prime \(p\) there is an algebraic automorphism \(b_p\) of \(H\) over \(\Gamma\) which preserves the simple classes over every field and satisfies
\[
                b_p(q\js_{1,p}(y))=q\js_{2,p}(y)
                                  \qquad (y\in\la_p).
\]
\end{lemma}
\begin{proof}
Use the same \(\ell,\iota\) on the two towers. The two pure tensor comparisons give an isomorphism of the pure groups through the common arithmetic group. After the identification of Paper X this gives an automorphism \(b_0\) of \(H\) over \(\Gamma\). It preserves the simple classes on every cover. Indeed both comparisons realize the same geometric reciprocity on classes. One can also check the classes on the good Frobenius polynomials, which determine the semisimple Galois class.

Compose the two local tensor isomorphisms through the arithmetic local functor, taking the inverse on one side. Here we use the placed maps with their common Artin pointing. In placing the maps over the chosen Weil localization, a transport over the identity of \(\Gamma\) acts through \(\HH\), so it can be included in the local isomorphism without changing its Artin normalization. On forgetting the local action the resulting identification is a tensor automorphism of the common fiber functor. It is therefore an element \(h_p\in H(\C)\). Its Artin action is the identity, so \(h_p\in\HH(\C)\). With the direction chosen from the first local action to the second we obtain
\[
             q\js_{2,p}(y)=h_p\, b_0(q\js_{1,p}(y))\,h_p^{-1}.
\]
Conjugation by \(h_p\) preserves classes on every \(H_F\), proving the claim.
\end{proof}

The simultaneous tensor assertion in this argument is stronger than a collection of isomorphisms of linear local parameters. It supplies an automorphism of \(H\). We still have to show that on the local image we may implement that automorphism with an element of the specified compact product.

\section{Simple factors and lifts of their representations}\label{lifting}

\begin{proposition}\label{lift}
For \(i\in I_{\mathrm a}\), every irreducible \(U_{i,\C}\)-module, viewed on \(D\) through the \(i\)-th projection, is the restriction of a simple algebraic coefficient over some number field. In particular \eqref{isogeny} is an isomorphism.
\end{proposition}
\begin{proof}
Choose a coefficient over \(\Q\) detecting \(i\), and let \(V\) be its semisimple geometric Galois representation. Let \(G\) be the algebraic monodromy group of \(V\). Use \(\iota\) to identify the coefficient fields. In the simply connected cover of \((G^\circ)^{\der}\), one simple factor identifies with \(U_{i,\C}\) by its map on Lie algebras. Give the desired representation \(M\) the trivial action of all other factors.

Pass to a finite field extension \(L/\Q\) containing \(\sqrt{-1}\) on which the monodromy group is \(G^\circ\). The projective action
\[
 \Gamma_L\longrightarrow G^\circ(k)
       \longrightarrow (G^\circ)^{\mathrm{ad}}(k)
       \longrightarrow \mathrm{PGL}(M)
\]
has a geometric linear lift \(Y\) by \cite[Proposition 3.4]{XVII}. We use the first assertion of that proposition, for an arbitrary irreducible module. Its subsequent weight-one assertion has extra hypotheses which are unnecessary here.

The two projective actions agree as homomorphisms on the arithmetic tensor group over \(L\), by density in the joint monodromy group of \(V|_{\Gamma_L}\) and \(Y\). This can be checked on the conjugation action on the matrix algebra \(\End(M)\), retaining its multiplication. Under the pure tensor comparison they therefore agree on \(Z_L\). On \(D\) the lift and the prescribed linear action on \(M\) differ by a continuous scalar character. Such a character is trivial on each simple factor and hence on the product. The lifted coefficient is irreducible already on \(D\).

Taking the representations of just one factor at a time separates the whole product, including its center. More explicitly, finitely many such representations give a faithful representation of any prescribed finite product, trivial on the remaining factors. All of them occur on \(\HH\) since passing to a field cover does not change \(\HH\). Thus the finite products are recovered as quotients of \(S\) and the resulting projections invert \eqref{isogeny}.
\end{proof}

\subsection{Hodge--Tate labels on the connected group}
For an irreducible \(\HH\)-module \(Y\), extend it to some \(H_L\) and use the pure comparison. For each embedding \(\tau\colon L\hookrightarrow\qb\), write \(B_\tau(Y)\) for the multiset of Hodge--Tate weights, with the cyclotomic character of weight one. We fix an embedding of \(\qb\) into \(k\) to index these weights. Passing to a larger \(L\) repeats the list over each prolongation. The resulting locally constant family on the embeddings of \(\qb\) is independent of the extension of \(Y\). Indeed after conjugating the matrices to agree on \(\HH\), two extensions agree over a common finite extension by the finite-level observation.

By \cite[Propositions 2.3 and 2.5, Lemma 3.1 and Proposition 3.2]{XVII} we have the following facts.
\begin{enumerate}
\item For \(\mwt(Y)=m\) and every complex conjugation \(c\in\Gamma\),
\[
                          B_{c\tau}(Y)=m-B_\tau(Y).
\]
After adjoining an imaginary quadratic field, the lists descend to a CM subfield. Indeed products of two complex conjugations leave every list fixed.
\item A character with all labels zero has finite image over its field of definition and is trivial on \(\HH\).
\item Every integer function on the embeddings of a CM field with constant sum on conjugate pairs occurs, after finite extension, as the labels of a geometric character.
\end{enumerate}
Here and below, when several such lists are used we may take one common Galois CM field for them. The action of \(\Gamma\) on \(\HH\)-types by transport permutes the labels by change of embedding on the source field. This uses compatibility with change of sheet, or directly restriction and conjugation of the geometric representations.

\begin{lemma}[Normalization at a split prime]\label{normalized}
Fix an imaginary quadratic field \(E\) and one of its embeddings \(\epsilon\) into \(\qb\). For every irreducible \(S\)-module \(M\) supported on one simple factor there is a unique isomorphism class of \(\HH\)-modules \(Y\) restricting to \(M\) and satisfying
\[
             \mwt(Y)=0,\qquad
             \min B_\tau(Y)=0\quad(\tau|_E=\epsilon).
\]
In particular every element of \(\Gamma_E\) stabilizing the class of \(M\) stabilizes this lift.
\end{lemma}
\begin{proof}
By Proposition~\ref{lift} there is a lift \(Y_0\) of some weight \(m\). Work on a Galois CM field containing \(E\) and carrying its lists. For each embedding \(\tau\) extending \(\epsilon\), prescribe
\[
             a_\tau=-\min B_\tau(Y_0),\qquad
             a_{\bar\tau}=-m-a_\tau .
\]
This gives one integer at every embedding, since exactly one member of each pair extends \(\epsilon\). The pair sums are \(-m\), so a character with these labels exists on \(\HH\). Twisting \(Y_0\) by it gives \(Y\).

After identifying their restrictions to \(S\), any two lifts differ by a character of \(\HH/S\). Indeed the ratio of their matrices at each element commutes with \(M(S)\), and \(M\) is irreducible. The normalizations make the character's labels zero over \(\epsilon\). Its weight is zero, so the labels at the other embeddings also vanish. This proves uniqueness. Transport by \(\Gamma_E\) preserves the chosen half of the embeddings and hence the normalization.
\end{proof}

The choice of half is useful even when the lists are short. If the lists have endpoints \(l,u\) and \(m-u,m-l\), the new endpoints are \(0,u-l\) and \(l-u,0\), respectively. Subtracting the minimum on both sides would give a pair sum \(u-l-m\), which can vary with the pair. Such shifts need not come from a single character.

\section{Rigidity over a decomposition group}\label{rigidity}
The next argument separates the action on connected types from the possible error on the components. All algebraic groups in the proof are over \(\C\), and conjugating elements are complex points until the last step.

\begin{lemma}[Testing a component]\label{component}
Suppose \(b\) satisfies the class hypothesis of Theorem~\ref{global} and is over \(\Gamma_F\). After composing on the left with an inner automorphism by an element of \(S\), it fixes \(\HH\) pointwise. For this adjusted automorphism there is a cocycle
\[
 c\colon \Gamma_F\longrightarrow Z(\HH),\qquad
             b(g)=c(\bar g)g ,
\]
where \(\bar g\) is the image of \(g\) in \(\Gamma_F\). If the class of a simple \(\HH\)-module \(Y\) is fixed by \(\gamma\in\Gamma_F\), then \(c(\gamma)\) acts trivially on \(Y\).
\end{lemma}
\begin{proof}
Every simple \(\HH\)-module extends to an open subgroup, so the restriction of \(b\) preserves its class. By connected reconstruction \cite[Proposition 4.2.1]{Dr} this restriction is inner. The map \(S\to{\HH}^{\mathrm{ad}}\) is onto on complex points. Indeed the adjoint coordinates are the simple adjoint quotients of the factors of \(S\), and lifts can be chosen independently. This gives the indicated adjustment. Equivalently, preservation of the simple classes fixes the connected based root datum, and one can implement the inner actions on the simple factors separately.

Now \(b(g)g^{-1}\) belongs to \(\HH\) and centralizes \(\HH\), since conjugation by \(g\) on \(\HH\) is unchanged. This ratio depends only on \(\bar g\) and satisfies
\[
               c(\gamma\delta)=c(\gamma)\,\gamma(c(\delta)).
\]
Its finite-dimensional projections are locally constant, since the ratio morphism factors through the profinite component group.

For the last assertion choose an algebraic quotient \(G\) of \(H_F\) such that \(Y\) comes from a representation of \(G^\circ\). Write \(\sigma\) for the component determined by \(\gamma\). The representation of \(G^\circ\) is invariant up to isomorphism under \(\sigma\). It extends to the inverse image of \(\langle\sigma\rangle\) in \(G\). In detail, take \(g_0\) in the component \(\sigma\), let \(e\) be the order of \(\sigma\), and choose a matrix \(A\) implementing \(g_0\) on \(Y\). The matrices \(A^e\) and \(Y(g_0^e)\) differ by a scalar. Rescale \(A\) so they agree. The resulting extension is regular on each of the finitely many components.

Pull back to the corresponding \(H_L\) with \(\gamma\in\Gamma_L\). The extension is simple, and any intertwiner with its pullback by \(b\) is scalar by irreducibility on \(\HH\). Therefore the matrices themselves agree. Evaluation at a lift of \(\gamma\) gives the assertion.
\end{proof}

This test only needs an extension over a subgroup containing the single component being tested. No choice of compatible intertwiners for the whole stabilizer is required.

\begin{lemma}[Central descent]\label{central}
Use the adjusted \(b\) and \(c\) of Lemma~\ref{component}. Suppose \(B\subset\Gamma_F\) is a subgroup with \(c(B)\subset S\). If \(B\) fixes some imaginary quadratic field pointwise, there exists \(z\in Z(S)\) such that
\begin{equation}\label{cb}
               c(\gamma)=z\,\gamma(z^{-1})\qquad(\gamma\in B).
\end{equation}
The same conclusion holds when \(B\) is open in \(\Gamma\).
\end{lemma}
\begin{proof}
In either case \(c(B)\subset Z(S)=\prod_{i\in I_{\mathrm a}} Z_i\), where \(Z_i=Z(U_{i,\C})\). Fix one factor and its stabilizer \(B_i\). Projection gives a cocycle \(c_i\colon B_i\to Z_i\).

Suppose first that \(B\) fixes \(E\) as in Lemma~\ref{normalized}. Let \(\gamma\in B_i\) and let \(\chi\) be a character of \(Z_i\) fixed by \(\gamma\). Choose a dominant weight with central character \(\chi\) invariant under every diagram automorphism preserving \(\chi\). One can take the unique minuscule representative for a nonzero class, and zero for the trivial class \cite[Lemma 2.4.7]{Dr}. The resulting one-factor module has class fixed by \(\gamma\). Lemma~\ref{normalized} lifts it to a \(\gamma\)-invariant class on \(\HH\). By Lemma~\ref{component},
\[
                         \chi(c_i(\gamma))=1.
\]
The dual of \(Z_i/(1-\gamma)Z_i\) consists precisely of the \(\gamma\)-invariant characters. We use multiplicative notation for the image of \(1-\gamma\). We have proved
\begin{equation}\label{cyctest}
                   c_i(\gamma)\in(1-\gamma)Z_i .
\end{equation}

If \(B\) is open, we can also apply this argument one element at a time. Choose a finite Galois extension \(N/\Q\) such that the coset of \(\gamma\) modulo \(\Gamma_N\) is contained in \(B_i\), with the same diagram action and the same \(c_i\)-value throughout the coset. Choose an imaginary quadratic field \(E\) disjoint from \(N\). There is a \(\gamma'\) in the coset acting trivially on \(E\). Apply the preceding argument to \(B\cap\Gamma_E\) and \(\gamma'\). This proves \eqref{cyctest} for \(\gamma\).

We recall the remaining finite-group argument of \cite[Lemma 2.4.5]{Dr}. The cocycle vanishes on the kernel of the action on \(Z_i\), by \eqref{cyctest}. The resulting finite action group has cyclic Sylow subgroups, since it is a quotient of a subgroup of a simple Dynkin diagram group. The only noncyclic possibility is \(S_3\) in type \(D_4\). The class restricts to zero on every Sylow subgroup by \eqref{cyctest}. Restriction followed by corestriction kills the class by each Sylow index, whose greatest common divisor is one. Thus for some \(z_i\in Z_i\) the equation \eqref{cb} holds on \(B_i\) in coordinate \(i\).

For clarity, to extend this solution to its orbit put
\[
                  z_{g i}=c(g)_{g i}\,g(z_i)\qquad(g\in B).
\]
Replacing \(g\) by \(gh\) for \(h\in B_i\) gives the same answer by the stabilizer equation. The cocycle law now gives \eqref{cb} in every coordinate. Take the product over the orbits.
\end{proof}

\subsection{Proof of Theorem~\ref{local}}
We work at \(p\) over \(\Q\). Start with \(b_p\) of Lemma~\ref{aut} and take \(a\in S\) such that
\(b=\Ad(a^{-1})b_p\) fixes \(\HH\) pointwise. Write \(u_r(y)=q\js_{r,p}(y)\).
The two maps have exactly the same Weil projection. Consequently
\[
 u_2(y)u_1(y)^{-1}\in q(D)\subset S,\qquad
 c(\bar y)=a^{-1}u_2(y)a\,u_1(y)^{-1}\in S ,
\]
using normality of \(S\). Here \(\bar y\) is the image in \(\Gamma\) of the local Weil coordinate. Let \(B\) be this image as \(y\) varies.

Choose an imaginary quadratic field in which \(p\) splits. For example, take \(\Q(\sqrt{-m})\) for a positive integer \(m\) such that \(-m\equiv 1\bmod p\) for odd \(p\), or \(-m\equiv1\bmod 8\) for \(p=2\). In either case \(-m\) is a square in \(\Q_p\). The entire decomposition group therefore fixes this field pointwise. By Lemma~\ref{central} there is \(z\in Z(S)\) with \(c(\bar y)=z\,\bar y(z^{-1})\). We conclude that
\begin{equation}\label{complexeq}
                     u_2(y)=az\,u_1(y)(az)^{-1}
                         \qquad(y\in\la_p).
\end{equation}
This is the step where it matters that the inner adjustment in Lemma~\ref{component} was made inside \(S\). The cocycle values to be removed have no remaining torus coordinate.

We pass to the compact group. Use the compact real form of each factor in Proposition~\ref{lift} and write \(az=d\,r\) by polar decomposition, with \(d\in\dd\) and \(r\) positive. In each finite-dimensional pure coefficient choose a \(K\)-invariant Hermitian form with distinct weights orthogonal. Then \(d\) acts unitarily and \(r\) by a positive operator. Indeed on each factor the positive part is in \(\exp(i\Lie U_i)\), and a coefficient uses only finitely many factors. On each weight space remove the identical scalar of pure time from the two operators in \eqref{complexeq}. What remains is unitary. If an invertible \(A\) intertwines two unitary actions then \(A^*A\) commutes with the first, so its unitary polar factor is still an intertwiner. Thus \(d\) works in every coefficient at once.

For every \(y\) the remaining discrepancy between the two maps lies in \(D\), by their common Weil projection. Its image under \(q\) is trivial. Proposition~\ref{lift} gives \(\ker(q|_D)=D_*\). This proves \eqref{conclusion}. Restriction and transport on the sheets, with the two transports over the same Weil element, give the field assertion by \cite[Lemma 5.4]{X} and \cite[Section 51.5]{XXIX}. Explicitly, if the transports are \(k_1,k_2\) in the direction from the old pointing to the new, \(k_2 d k_1^{-1}\) lies in \(D\) and its projection to \(\dd\) gives the new conjugator. \hfill\(\square\)

\section{Rigidity over the component group}\label{absrigid}
To prove Theorem~\ref{global} we must control the part of the central cocycle which is invisible to the derived group. At the finite place this part vanished by the Weil projection. Globally we will remove it using the arithmetic of characters.

Let \(T=\HH/S\) and \(A=X^*(T)\). Write \(\Sigma_L\) for the embeddings of \(L\) into \(\qb\). There is a \(\Gamma\)-equivariant description
\begin{equation}\label{torus}
 A=\varinjlim_{L}
      \{f\colon \Sigma_L\to\Z\mid f(\tau)+f(\bar\tau)
                               \text{ is independent of }\tau\}.
\end{equation}
Here \(L\) runs through the finite Galois CM fields in \(\qb\), with pullback along restriction of embeddings. The action is by change of embedding of the field of definition, so it permutes the pairs and can interchange their two members. To prove \eqref{torus}, extend a character to a finite cover and read its Hodge--Tate labels. The three facts in Section~\ref{lifting} give the indicated range, injectivity and surjectivity. The weight map \(A\to\Z\) is the common pair sum and is onto by using a single imaginary quadratic field. Its kernel \(P\) is the union of the lattices
\[
                   P_L=\{f\mid f(\bar\tau)=-f(\tau)\}.
\]
Choosing one embedding in each pair gives a signed permutation basis of \(P_L\).

\begin{lemma}\label{toruscocycle}
Let \(r\colon \Gamma_F\to T(\C)\) be a cocycle. Suppose \(r_\gamma(f)=1\) whenever \(\gamma f=f\), where \(T(\C)=\Hom(A,\C^\times)\). Then \(r\) is a coboundary.
\end{lemma}
\begin{proof}
First restrict the values to \(P_L\). We seek a homomorphism \(t_L\colon P_L\to\C^\times\) satisfying
\begin{equation}\label{torusequation}
            r_\gamma(f)=t_L(f)/t_L(\gamma^{-1}f).
\end{equation}
Work on one orbit of pairs of basis elements \(\{e,-e\}\). If some \(h\) sends \(e\) to \(-e\), choose \(t_L(e)\) with square \(r_h(e)\). This value of \(r_h(e)\) is independent of \(h\) by the cocycle law and the assumption on the stabilizer of \(e\). If no such element exists, take \(t_L(e)=1\). Transport by
\[
                   t_L(ge)=r_g(ge)t_L(e)
\]
and use inversion at the negatives. The stabilizer condition gives independence of the transport to \(ge\), and the square equation gives consistency when a negative occurs in this orbit. The cocycle law gives \eqref{torusequation} on the whole signed basis.

To make the choices simultaneous, on the subgroup of \(P\) generated by the differences \(f-\gamma^{-1}f\) prescribe the value \(r_\gamma(f)\) on each difference. Every relation is finite and occurs on some \(P_L\), so the prescription is consistent. Since \(\C^\times\) is divisible, it extends to a homomorphism on \(A\). Remove the corresponding coboundary. This preserves the hypothesis and makes every value trivial on \(P\).

The remaining cocycle factors on the character side through \(A/P=\Z\), on which \(\Gamma_F\) acts trivially. It is given by an ordinary homomorphism \(\lambda\colon \Gamma_F\to\C^\times\) raised to the weight. For any imaginary quadratic \(E\), the function with values \(1,0\) at its two embeddings has weight one and is fixed by \(\Gamma_{FE}\). Thus \(\lambda|_{\Gamma_{FE}}=1\). Take two such fields giving distinct quadratic extensions of \(F\). Their two index-two subgroups generate \(\Gamma_F\), proving the assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{global}]
Apply Lemma~\ref{component}. Each \(f\in A\) gives a one-dimensional \(\HH\)-type, so the image of \(c\) in \(T\) satisfies Lemma~\ref{toruscocycle}. Lift the point of \(T(\C)\) implementing this coboundary to \(Z(\HH)(\C)\). Indeed \(Z(\HH)\to T\) is onto by the central product description of connected reductive groups at finite level. Equivalently the map on character groups is injective, since the center maps onto the abelianization at each connected reductive stage. These statements pass to the limit because a surjection of connected reductive groups maps center onto center. Divisibility of \(\C^\times\) now gives the lift.

Remove its conjugation. This keeps the adjustment trivial on \(\HH\), preserves classes on each open subgroup and leaves \(c\) with values in \(Z(S)\). Apply the open-subgroup assertion of Lemma~\ref{central} to \(B=\Gamma_F\). If \(b\) already induced the identity modulo \(S\), the torus step was unnecessary. The two remaining adjustments lie in \(S\).
\end{proof}

\section{Parameters covered by the comparison}\label{applications}

\begin{proposition}\label{criterion}
For a \(\Gamma_F\)-orbit \(O\) of simple factors, let \(L_O\) be the conjugation action of \(Z_F\) on
\(\bigoplus_{i\in O}\Lie(U_i)_{\C}\).
Then \(O\subset I_{\mathrm a}\) if and only if \(L_O\) is algebraic at infinity. If \(V\) is any continuous finite-dimensional representation of \(Z_F\) such that \(\End(V)\) is algebraic at infinity, it factors through \(Z_F^{\mathrm a}\).
\end{proposition}
\begin{proof}
If \(i\in O\) is detected, choose \(Y\in\cat_{\Q}\) detecting it. The differential on \(\Lie(U_i)_{\C}\) is injective by simplicity. Conjugation gives injections on all factors in \(O\), and their images have direct sum since the images are commuting simple ideals in their sum. This embeds \(L_O\) into \(\End(Y)|_{Z_F}\). Conversely \(L_O\) itself detects every factor in the orbit, and we can induce to \(\Q\). For the last assertion use the same differential argument with \(V\) at every orbit acting nontrivially on \(V\).
\end{proof}

In particular a time twist or an arbitrary scalar character does not affect this test. For a unitary parameter write the characters at one infinite embedding as
\[
        |z|^{it_j}(z/|z|)^{k_j},\qquad t_j\in\R,\quad k_j\in\Z.
\]
The endomorphism test there says exactly that all \(t_j\) coincide and all \(k_j\) have the same parity. Indeed the ratios must be of the form \(z^a\bar z^{-a}\). The scalars and parities can vary from one embedding to the next.

Theorem~\ref{local} works simultaneously for all continuous homomorphisms \(P\colon Z_F\to M\) killing \(D_*\). Their local conjugators are \(P(d_v)\). When \(M\) is a linear algebraic group one may use Proposition~\ref{criterion} in a faithful representation. For comparison, \cite[Proposition 14.1]{XXVIA} gives geometric reciprocity for bounded homomorphisms with algebraic coefficients, including simultaneous local pairs in the chosen target. Here the comparison is across two choices of curve, uses the canonical identification over Weil, and gives the same element before applying any of the homomorphisms.

In fact \(Z_F^{\mathrm a}\) is the quotient retaining \(W_F\) and all algebraic coefficients over \(F\). The kernel of the joint maps to \(W_F\) and \(H_F(\C)\) is exactly \(D_*\) by Proposition~\ref{lift}. Thus the comparison also applies to arbitrary tensor constructions mixing Weil representations with algebraic coefficients. It can be combined factor by factor with the additional orbits treated by \cite[Proposition 6.4]{X}.

\section{Comparison from discrete multiplicities}\label{spectral}

We now take the prepared towers of \cite[Notation 2.1 and Theorem 31.2]{XXII}. They are available for each prescribed admissible initial price. The proof of that theorem retains the pure and local comparisons used above. We will use the individual multiplicity and pinned trace formulas on each of the two towers. All the local groups, the pinnings, the additive character and the local Langlands conventions are the same on the two sides. In particular we use the ordinary local packets, with the disjointness and Whittaker normalization of \cite[Lemma 9.3]{XXII}. The groups of automorphic forms and their multiplicities are defined before choosing either tower.

\subsection{A single factor over its stabilizer field}

Let \(i\) be any simple factor, including one outside \(I_{\mathrm a}\). In this section \(F\) is the field of its stabilizer, so \(\Gamma_F\) preserves \(i\). Everything in this subsection holds also with \(F\) replaced by any finite extension of it. Write \(J=U_{i,\C}\), and let \(T_J\) be its pinned maximal torus. The group
\[
             R=(J\times T_J)/\{(z,z^{-1}):z\in Z(J)\}
\]
has derived group \(J\), center \(T_J\) and quotient \(R/J=T_J/Z(J)\). Give it the pinned Weil action from \(i\). The fundamental weights and the simple roots give permutation bases on the character lattices of the two tori. Let \(G\) be the quasi-split group with this dual group and action.

Use the full projection of \cite[Proposition 8.2]{X},
\[
                   P\colon Z_F\longrightarrow R\rtimes W_F .
\]
It is bounded in the dual coordinates, its restriction to \(D\) is the projection to \(U_i\), and its abelianization is a Weil cocycle. For a finite \(E/F\) restrict \(P\) to \(Z_E\), writing \(P_E\) for this map. Its image of \(D\) is still the full compact form of the derived group. Its good Frobenius classes up to finite omission are called its exterior. The localizations are unramified almost everywhere and the exterior is common to the two towers \cite[Lemma 8.1 and Proposition 8.2]{X}. Write \(y_{r,E}\) for the entire tuple of localizations on tower \(r\), including the infinite ones.

The next number uses the exterior alone. At each place use the pinned Whittaker datum, with the global additive character transported by trace. Put \(m_i(E)\) equal to the sum of discrete multiplicities of the locally generic tensors for these data on \(G(\mathbb A_E)\) with the given exterior and split central prescription of \(P_E\). We will see that the sum has at most one nonzero term. We use multiplicity in the spectrum, so even that term may \emph{a priori} exceed one.

\begin{proposition}\label{mass}
Let \(c_{i,E}\) be the action on the simple Lie algebra of \(J\) through \(P_E\). On either prepared tower the ordinary weight of \cite[Definition 215.1]{XXII} satisfies
\begin{equation}\label{massvalue}
                       h(c_{i,E})=m_i(E).
\end{equation}
In particular this weight is a nonnegative integer independent of the prepared tower and of the bounded central lift. If \(m_i(E)>0\), the entire two tuples \(y_{1,E},y_{2,E}\) agree up to one dual conjugacy at each place. The same positivity is equivalent to occurrence of the exterior as that of an irreducible automorphic subquotient on the quasi-split model. In that case the pinned tensor has a cuspidal copy with nonzero global Whittaker period.
\end{proposition}

\begin{proof}
First count on one tower. The exterior of \(P_E\) admits exactly one strict class of bounded ordinary positions by fullness and \cite[Proposition 8.3]{X}. All the hypotheses on the two permutation tori there hold also after restricting the diagram action. This class is elliptic, since the invariant subspace in the derived Lie algebra under the full compact form is zero. Its exact centralizer is \(Z(R)^{W_E}\), a connected torus. Indeed it must centralize \(U_i\) and then be fixed by the pinned action. In particular the exact centralizer modulo the connected fixed center has order one.

At this exterior no nontrivial Arthur group occurs. In a faithful representation of the dual group with its finite diagram group, a nonzero diagonal weight of the Arthur group would give an eigenvalue of modulus different from one at a good place. The bounded part commutes with that group and has unitary eigenvalues. This contradicts boundedness of the prescribed exterior. This is the argument of \cite[Corollary 221.3]{XXII}. Consequently the multiplicity formula \cite[Theorem 1.2]{XXII} and disjointness of the ordinary packets force every contributing generic tensor to be the pinned member at \(y_{r,E}\). The center has a permutation character basis, so there is no locally trivial central ambiguity, as in \cite[Section 215.1]{XXII}.

Apply the pinned trace formula \cite[Proposition 215.5]{XXII} with the identity as component operator. There is one strict class at the tuple, its denominator is one, and the centralizer modulo the connected fixed center contributes a single term. Its connected centralizer model is \(R\) itself. The product in \cite[Equation (215.2)]{XXII} consists of the single weight of \(c_{i,E}\). This proves \eqref{massvalue}, also when the answer is zero. The invariance under a change of bounded central lift follows from \cite[Definition 215.1 and the discussion following it]{XXII}.

If this multiplicity is positive, the very same automorphic representation occurs when counted on the other tower. Its ordinary local packets have the same labels by disjointness. We obtain equality of the two tuples, with conjugacy of the entire maps at every place.

For the last assertion suppose any automorphic subquotient with the exterior occurs. Its exterior is tempered. By \cite[Theorem 258.2]{XXII} and \cite[Definition 2.2 and Proposition 2.3]{XXIV} its tuple admits a generic presentation and is realized by a bounded ordinary position. This position is \(P_E\) up to conjugacy. The tuple is isolated in the terminology of that proposition. Indeed, otherwise the last proper step would supply a position on the preceding extension, again by Proposition 2.3. Composing its realization with the step would give the same exterior with the image of \(D\) in the inverse image of a proper connected projective centralizer. This is impossible since the derived image of \(P_E\) is Zariski dense in \(J\). Isolation gives a cuspidal copy of the pinned member with nonzero global Whittaker period. Conversely a positive discrete count gives occurrence. By \cite[Corollary 210.5]{XXII} all the discrete copies at this tuple are cuspidal. Hence our count agrees with the cuspidal count used in \cite[Section 9.3]{X}.
\end{proof}

For types \(A,B,C,D,G_2\), \cite[Theorem 224.1]{XXII} now gives
\begin{equation}\label{one}
                      m_i(E)=1\qquad(E/F\text{ finite}).
\end{equation}
This includes a nontrivial diagram action, even triality. The argument did not test integrality at infinity.

\subsection{The trace of a field automorphism}

The numerical hypothesis in \cite[Equation (9.2)]{X} asks for a cyclic operator whose trace is the downstairs count. For split \(E_8\) the cyclic computation is already in \cite[Lemmas 11.1 and 33.2]{XXVIA}, and West \cite[Section 1]{West} discusses the resulting system of trace conditions. We use the same component formula on the enhanced models for all diagrams. Here the centralizer need not be trivial. It will be precisely the connected fixed center, including after restriction of scalars. The whole Galois character, with its simultaneous constraints on intermediate fields, then enters the comparison.

\begin{theorem}\label{deck}
Let \(L/F\) be a finite Galois extension. On the multiplicity space \(V_L\) of the pinned tensor at \(y_{r,L}\) there is an action of \(\Gal(L/F)\) such that
\begin{equation}\label{charformula}
 \dim V_L=m_i(L),\qquad
 \operatorname{tr}(\gamma\mid V_L)=m_i(L^{\langle\gamma\rangle})
                              \quad(\gamma\in\Gal(L/F)).
\end{equation}
In particular this character is the same on both towers. For every cyclic extension \(E'/E\) of prime degree~\(l\) over this stabilizer field,
\begin{equation}\label{congruence}
                        m_i(E')-m_i(E)\in l\Z_{\ge 0}.
\end{equation}
\end{theorem}

\begin{proof}
The field automorphisms preserve the quasi-split pinning, the Whittaker character defined by trace, and the packet tuple up to conjugacy since the position restricts from \(F\). The generic lines normalize the local intertwiners. More explicitly, for the pinned tensor choose a nonzero Whittaker functional, unique up to scalar by local uniqueness and the restricted tensor product. Each intertwiner for a field automorphism has a unique scaling preserving this functional. Products preserve it too. Thus the intertwiners form an action, with the local Whittaker normalization. Equivalently one can use the local functionals at each place, normalized on the spherical vectors almost everywhere. Combining these intertwiners with the ordinary action on automorphic functions gives an action on the multiplicity space. When the multiplicity is zero, this gives the action on the zero space. The normalization agrees over every intermediate field by transitivity of the field trace.

Fix \(\gamma\), put \(E=L^{\langle\gamma\rangle}\) and \(n=[L:E]\). View the problem over \(E\) on \(\operatorname{Res}_{L/E}G_L\). Since the original group descends to \(E\), the dual kernel is \(R^n\) with the diagonal pinned action from \(E\) and the permutation of the \(n\) sheets. The deck operator \(\theta\) is the cycle given by \(\gamma\), with zero character twist. The split central prescription is invariant. The induced position \(Q\) has a diagonal representative. If \(P_E(x)=(p(x),w)\), put
\[
                      Q(x)=((p(x),\ldots,p(x)),w).
\]
This is a homomorphism since permutation fixes the diagonal. It corresponds to \(P_L\) by restriction to the distinguished sheet. In particular its entire local tuple is the tuple upstairs, in restriction of scalars notation. Its centralizer is the connected fixed center of \(R^n\). To see this, commute first with the diagonal copy of \(U_i\), which forces every coordinate to be central, then take Weil invariants. That center is connected since the action permutes a character basis. Thus \(Q\) is elliptic and its exact centralizer denominator is one.

There is exactly one strict class at the tuple. Indeed, projection on the distinguished sheet over \(Z_L\) yields a position with the tuple of \(P_L\), unique up to \(R\)-conjugacy. The usual induced-group correspondence determines the whole class from that sheet. Explicitly, after matching there, choose one element of \(Z_E\) carrying the distinguished sheet to each other sheet. Its two transports determine the change of coordinates on the latter sheet. Independence of the transport follows from equality on \(Z_L\), and the multiplication law intertwines the two positions. This is the sheet calculation of \cite[Lemma 27.5]{XXII}, with the common Weil and sheet markings on the localizations.

Apply \cite[Proposition 215.5]{XXII}, now with the component \(\theta\). This formula allows restriction of scalars and an operator moving the split center. Here \(\theta\) itself centralizes \(Q\). Every other partner is its translate by the connected fixed center, so there is just one term. The connected centralizer of \(\theta\) in \(R^n\) is diagonal \(R\), and the action on its one derived ideal is \(c_{i,E}\). The weight in that term is \(h(c_{i,E})=m_i(E)\) by Proposition~\ref{mass}. The left side uses the Whittaker normalization just specified. This proves \eqref{charformula}.

Finally every nonidentity element on a prime cyclic step has the same trace \(m_i(E)\). The multiplicity of any nontrivial character of this cyclic group is \((m_i(E')-m_i(E))/l\) by character orthogonality. This gives \eqref{congruence}.
\end{proof}

\begin{corollary}\label{intermediate}
Let \(\chi\) be any irreducible character of \(B=\Gal(L/F)\). Then
\begin{equation}\label{positivechar}
             \frac1{|B|}\sum_{\gamma\in B}
                    \overline{\chi(\gamma)}\,m_i(L^{\langle\gamma\rangle})
                       \in\Z_{\ge 0}.
\end{equation}
For \(B=S_3\) put \(a=m_i(L)\), \(b=m_i(L^{C_2})\), \(c=m_i(L^{C_3})\) with \(C_j\) of order \(j\). Then \(3b\le a+2c\) and \(a+2c-3b\) is divisible by six.
\end{corollary}
\begin{proof}
The left side of \eqref{positivechar} is the multiplicity of \(\chi\) in \(V_L\). For the sign character use the three transpositions and the two elements of order three.
\end{proof}

The simultaneous restriction is stronger than the congruences for individual cyclic steps. The numerical assignment \(m_i(F)=0\), \(a=b=3\), \(c=0\) satisfies every prime cyclic step in this lattice. It would give multiplicity \(-1\) for the sign character. This example tests the numerical conditions only.

\subsection{The finite extension seen at a bad place}

Here is a refinement of the descent argument in \cite[Propositions 9.2--9.4]{X}. Only a finite quotient of a local decomposition group matters. It is specified by the first tower and the factor before we choose a field for testing occurrence.

Fix a finite place \(v\) of \(F\). Let \(\alpha\colon \WF\to\Aut(U_i)\) be conjugation by the first local map. Put
\[
                 B_v=\overline{\alpha(\WF)},\qquad
                 Q_v=B_v/B_v^\circ .
\]
Let \(N_v/F_v\) be the finite Galois extension cut out by the continuous finite quotient \(\WF\to Q_v\). We fix all local fields in an algebraic closure of \(F_v\). For a positive integer \(d\) set
\[
        \mathcal N(d)=
          \left\{\sum_{l\mid d,\ l\ \mathrm{prime}} l a_l:
                                   a_l\in\Z_{\ge 0}\right\},
                 \qquad \mathcal N(1)=\{0\}.
\]

\begin{theorem}\label{fieldtest}
Suppose that the two local maps on the one-factor quotient over \(F\) at \(v\) are not conjugate by \(U_i\).
\begin{enumerate}
\item For every finite \(E/F\) with a place \(w\) above \(v\) such that \(E_w\cap N_v=F_v\), we have \(m_i(E)=0\).
\item For every finite Galois \(L/F\) and \(u\mid v\),
\begin{equation}\label{necessary}
                m_i(L)\in\mathcal N([L_u\cap N_v:F_v]).
\end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
First, if \(m_i(E)>0\), Proposition~\ref{mass} gives equality of the localized tuples at \(w\). The abelianizations of the two actual maps agree as maps by the common Weil pointing. By \cite[Proposition 8.3 and Theorem 9.1]{X} the conjugator can be chosen in \(U_i\). This uses the enlarged group \(R\), where every invariant in the abelianization has an invariant central lift. Transport the pointings from \(v\).

Recall the residual description of \cite[Proposition 6.6]{X}. After alignment of the Deligne image \(\sigma\) and of a Frobenius lift, the discrepancy is a cocycle of \(Q_v\) with values in
\[
              C=U_i^{B_v^\circ}\cap Z_{U_i}(\sigma(\SU(2))).
\]
A conjugator for the restricted maps must belong to \(C\). Indeed the closure of the image of \(W_{E_w}\) has finite index in \(B_v\) and hence contains \(B_v^\circ\), where the discrepancy is trivial. It must also centralize the common Deligne image. The image of \(W_{E_w}\) in \(Q_v\) is \(\Gal(N_v/(N_v\cap E_w))\). Thus if the intersection is trivial over \(F_v\), the equation for this conjugator is the coboundary equation on all of \(Q_v\). This contradicts the assumed failure at \(v\).

For the second assertion put \(\Delta=\Gal(L_u/F_v)\), viewed as a decomposition subgroup of \(\Gal(L/F)\), and \(M=L_u\cap N_v\). Choose a subgroup \(A\subset\Delta\) minimal under inclusion among those mapping onto \(\Gal(M/F_v)\). For \(E=L^A\) the indicated completion is \(L_u^A\), whose intersection with \(N_v\) equals \(F_v\). Hence \(m_i(E)=0\).

All prime divisors of \(|A|\) divide \([M:F_v]\). In fact, if a prime \(l\) divides the former and not the latter, a Sylow \(l\)-subgroup \(P_0\) of \(A\) is contained in the kernel \(K_0\) of the surjection. The Frattini argument gives \(A=K_0 N_A(P_0)\), so minimality forces \(P_0\) normal in \(A\). A complement to this normal Hall subgroup maps onto the same quotient, a contradiction. Here we use Schur--Zassenhaus.

The local Galois group \(\Delta\) is solvable, by the filtration by inertia and wild inertia. Thus \(A\) admits a series with prime cyclic factors. Apply \eqref{congruence} along the corresponding tower from \(E\) to \(L\) and add the differences. This proves \eqref{necessary}.
\end{proof}

The bound in \cite[Proposition 9.3]{X} uses primes in the entire decomposition group, subject to the trace and placement hypotheses there. Here we have supplied both inputs on the prepared towers and discarded all primes outside the indicated intersection. For example, if this intersection has degree a power of one prime \(l\), a positive count prime to \(l\) suffices for the comparison, even if the local degree has many other divisors. If \(m_i(L)=1\) for any one finite Galois extension, comparison holds at every place. If also \(L/F\) is solvable, \eqref{congruence} gives \(m_i(F)=1\).

\begin{proof}[Proof of Theorem~\ref{prepared}]
For each orbit take a representative \(i\) over its stabilizer field \(F\). The factors detected by algebraic coefficients are treated by Theorem~\ref{local}. In types \(A,B,C,D,G_2\) use \eqref{one}. On every other orbit in the statement use Proposition~\ref{mass} and the full projection, or Theorem~\ref{fieldtest}. All comparisons are in the specified kernel. By \cite[Lemma 6.1 and Theorem 9.1]{X}, comparison at all places of the stabilizer field gives comparison on the orbit. Take the product of the resulting conjugators over distinct orbits. Restriction and transport then work as in the proof of Theorem~\ref{local}.
\end{proof}

In particular, on this quotient the tuple tests of \cite[Corollary 7.5]{X} agree without having to compare their values one at a time. The towers here carry the stated comparison and multiplicity data. We do not infer that arbitrary markings have these extra data, or that every exceptional exterior occurs.

\section{The size and the boundary of the product}\label{sizepf}

\subsection{From algebraic monodromy to factors}
For a semisimple geometric representation of \(\Gamma_F\), the connected algebraic monodromy group is a quotient of \(\HH\) by pure comparison. Each simple ideal in the derived Lie algebra of this quotient comes from a unique simple factor of \(S\). Indeed images of different factors are commuting normal subgroups, and the image of a finite product suffices. Thus arbitrarily large multiplicity in finite-dimensional algebraic monodromy groups gives infinitely many distinct factors of \(S\).

There are at most countably many factors even in \(D\). Every factor is detected by a continuous irreducible representation of \(K\) by Peter--Weyl, and each such representation detects only finitely many. On extending trivially over time, the classes have the centered cuspidal labels of \cite[Theorems 1.1 and 1.2]{VIII}. In each rank these occur in the separable cuspidal space modulo the connected positive real center, and inequivalent irreducible summands are orthogonal. This gives the countable bound.

\subsection{Classical types}
For each classical type take a connected Shimura variety of Hodge type at sufficiently small level, with an abelian scheme from a symplectic embedding. We recall the choices to keep track of the simple group that acts.
\begin{itemize}
\item For \(A_r\) use the unitary similitude group over an imaginary quadratic field with signature \((1,r)\). The alternating form is the rational trace of the Hermitian form multiplied by a nonzero purely imaginary scalar, with sign chosen for the polarization. The derived group becomes \(\SL_{r+1}\) over \(\C\).
\item For \(C_r\) take the Siegel datum of genus \(r\), with derived group \(\Sp_{2r}\).
\item For \(B_r\) and \(D_r\) use \(\GSpin(V)\), with a rational quadratic space of signature \((2r-1,2)\) and \((2r-2,2)\), respectively. Use the Kuga--Satake symplectic representation of the Clifford algebra by left multiplication.
\end{itemize}
Use the simple ranks, taking \(B_r\) for \(r\ge 3\) and \(D_r\) for \(r\ge 4\) to avoid repetitions. For the PEL constructions see \cite[Sections 6 and 8, especially Example 8.5 and Theorem 8.17]{Milne}. For the spin embedding see \cite[Sections 3.4--3.7, especially Lemma 3.6]{MP}. In every case the representation is nontrivial on the indicated almost simple derived group.

After finite extension of the field of definition take a geometrically connected component \(X\) with its abelian scheme. On the complex uniformization the rational homology local system has monodromy the corresponding representation of the arithmetic subgroup. Its intersection with the derived group is arithmetic there, and the latter group has no compact real simple factor. Borel density gives the full derived group in the connected Zariski closure. Conversely the connected derived group of the closure is contained in this group. Comparison of Betti and étale cohomology gives the same derived Lie algebra for geometric \(\ell\)-adic monodromy. Here one uses the density of the topological fundamental group in the geometric étale fundamental group and the closedness of algebraic subgroups in the \(\ell\)-adic topology.

On \(X^n\) take the direct sum of the \(n\) pullbacks of the rational Tate module, one from each coordinate. The geometric monodromy has the \(n\) independent derived factors, by the product uniformization. Its connected derived group is normal in the connected arithmetic monodromy group, since the geometric fundamental group is normal and the connected derived subgroup is characteristic. In particular its simple ideals survive in the latter Lie algebra.

For one \(\ell\) a closed point has specialization image open in the arithmetic image by Hilbert irreducibility \cite[Fact 3.3.1.1]{CK}. To recall the argument, the compact \(\ell\)-adic image has an open normal subgroup contained in its Frattini subgroup. Apply Hilbert irreducibility to the resulting finite connected cover, obtaining a closed point with full image in the finite quotient. Its closed image is then the whole compact group. In particular specialization preserves the connected Zariski closure. The specialized representation is the rational Tate module of a product of abelian varieties over a number field. It is geometric and semisimple. We have obtained \(n\) copies of the specified simple ideal for every \(n\).

\subsection{Exceptional types}
Patrikis \cite[Theorem 5.1]{Pat} supplies, at a fixed sufficiently large admissible prime \(\ell\) for each exceptional type, infinitely many nonconjugate geometric representations of \(\Gamma\) with Zariski-dense image in the corresponding dual \(L\)-group with finite diagram part. We take the simply connected group on the original side, so the connected dual group is adjoint. In type \(E_6\) retain the outer involution. We only use the density assertion, with no prescription of the Hodge--Tate cocharacter.

Write \(J\) for the connected adjoint group. Its conjugation representation, with the diagram action included, realizes the target in \(\Aut(J)\). These representations on the Lie algebra are semisimple, since their Zariski closures are reductive. The pure comparison gives homomorphisms
\[
                            f\colon H\longrightarrow\Aut(J)
\]
with \(f(\HH)=J\). The bracket and all the tensors specifying the action are carried along by the tensor comparison. Each \(f\) uses a single simple factor of \(S\) on \(\HH\).

If two homomorphisms use the same factor, their restrictions to \(\HH\) are identified by an automorphism of \(J\). Indeed they kill the connected group's center, and both identify the same adjoint quotient with \(J\). After conjugating one of the two homomorphisms in \(\Aut(J)\), these restrictions agree. For any \(g\in H\), the quotient of the values now centralizes \(J\) in \(\Aut(J)\), so is trivial since \(J\) is adjoint. Thus the maps are conjugate in \(\Aut(J)\), which contains the connected target with finite index. The same holds back on the arithmetic side by the fixed fiber comparison. Only finitely many conjugacy classes in Patrikis's family can therefore use any one factor. This proves infinite multiplicity for all five exceptional types.

\subsection{Factors missed by algebraic coefficients}
We give a family showing why the product in Theorem~\ref{local} is a genuine restriction. Take level-one Hecke--Maass cusp forms on the modular surface with distinct positive spectral parameters \(t\), so the Laplace eigenvalue is \(1/4+t^2\). There are infinitely many such parameters by Selberg's Weyl law \cite[p.~277]{Mu}. The corresponding centered cuspidal representations give irreducible two-dimensional unitary parameters \(P_t\) of \(Z_{\Q}\) by \cite[Theorems 1.1 and 1.2]{VIII}. At finite places they are unramified with trivial monodromy. At infinity the two characters on \(\C^\times\) are \(|z|^{2it}\) and \(|z|^{-2it}\), up to ordering, by the real spherical principal series parameter. The possible common sign on \(\R^\times\) disappears on \(\C^\times\).

Let \(C_t=P_t(K)\). The finite component quotient of \(C_t\) is a quotient of \(\Gamma\) unramified at every finite prime. It is trivial by the discriminant bound for number fields over \(\Q\). Thus \(C_t\) is connected. An abelian compact group cannot act irreducibly in dimension two, so \(C_t^{\der}=\SU(2)\). Indeed the nonzero semisimple Lie subalgebra of \(\mathfrak{su}(2)\) must be the whole Lie algebra. Exactly one factor \(U_{i(t)}\) of \(D\) maps onto this group. It is of type \(A_1\) and is stable under \(\Gamma\).

The conjugation action on \(\Lie(U_{i(t)})_{\C}\) identifies with the action on trace-zero endomorphisms of \(P_t\). Its infinite characters are
\[
                            1,\quad |z|^{4it},\quad |z|^{-4it}.
\]
Consequently \(i(t)\notin I_{\mathrm a}\) by Proposition~\ref{criterion}. Moreover different positive \(t\) give different factors, since this adjoint action is intrinsic to the factor. This proves the remaining assertion of Theorem~\ref{size}. \hfill\(\square\)

The example separates the scope of two methods. These particular factors are covered by the type \(A_1\) result of Paper X. To extend the present comparison to the full group one would need control of the remaining orbits without the pure tensor comparison on their adjoint actions.

\section*{Acknowledgment}
I asked Astra, an AI assistant from OpenAI, to study OpenAI's arithmetic tensor geometry, synthetic arithmetic cohomology and, in particular, the new arithmetic tensor curve, with attention to independent work using these constructions. Astra chose the comparison problem in Paper X, developed the proofs, checked the cited inputs against the arguments and drafted the manuscript.

\end{document}